\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{graphicx}
\graphicspath{{../Figures/}}
\usepackage{tikz}

\newcounter{changemark}
\newcommand{\MarginInsertionGlyph}{%
  \begin{tikzpicture}[x=.78ex,y=.78ex,baseline=-.45ex]
    \node[font=\scriptsize\sffamily,inner sep=0pt,outer sep=0pt,text=black!35]
      at (0,1.08) {a};
    \draw[draw=black!35,line width=.52pt,line cap=round,line join=round]
      (-.72,.28)--(0,-.50)--(.72,.28);
  \end{tikzpicture}%
}
\newcommand{\ChangeStart}{%
  \stepcounter{changemark}%
  \tikz[remember picture,overlay]\coordinate (changestart-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=12mm]current page.west |- changestart-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}
\newcommand{\ChangeEnd}{%
  \tikz[remember picture,overlay]\coordinate (changeend-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=-12mm]current page.east |- changeend-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}

\title{\vspace{-1.5em}Motion and Animation in Multiplication}
\author{Frédéric D. W. Heidenthal-König\enspace\enspace\textit{in}\enspace\enspace D\kern0.141em I\kern0.141em A\kern0.141em L\kern0.141em O\kern0.141em G\kern0.141em U\kern0.141em E}
\date{12 May 2026}

\newtheorem*{remark}{Remark}
\newtheorem*{proposition}{Proposition}

\usepackage{tikzpagenodes}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Motion and Animation in Multiplication},pdfauthor={Frédéric D. W. Heidenthal-König},pdflang={en}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{compproposition}{Proposition}
\newtheorem{corollary}{Corollary}

\theoremstyle{remark}
\newtheorem*{compremark}{Remark}
\newcommand{\ComplementStartMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (compstart) at (0,0);%
    \node[anchor=east,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=-4mm]current page text area.west |- compstart) {\_};%
  }%
}
\newcommand{\ComplementEndMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (compend) at (0,0);%
    \node[anchor=west,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=4mm]current page text area.east |- compend) {\_};%
  }%
}
\begin{document}

\maketitle
\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{D\'epos\'e le} 12 mai 2026. DOI de version : 10.5281/zenodo.20130522.\\
  \textit{Version canonique :} 15 septembre 2026. DOI de r\'ef\'erence : 10.5281/zenodo.22776599.\\
  1 novembre 2026. \textit{\'Etat : version canonique pr\'ecis\'ee.}
};
\end{tikzpicture}

\begin{tikzpicture}[remember picture,overlay]
  \node[anchor=center,inner sep=0pt] at
    ([xshift=4.5mm,yshift=-19.9mm]current page.north west) {\MarginInsertionGlyph};
\end{tikzpicture}

\begin{abstract}
We record immanent coordinate systems carried by the support of the
multiplication tables. The support is first a one-dimensional indicator sequence
of occupancy. Euclidean division defines a quotient--remainder coordinate
system; arranging the row into an \(n\times n\) chamber defines a finite frame
coordinate system; extending that frame defines a Cartesian reading; comparison of successive chambers under \(n\mapsto n+1\) selects a distinguished
frame reading. The corresponding coordinates are introduced as Zusean coordinates.
Motion is reserved for fixed-integer Euclidean transport --- Animation, for
frame-to-frame chamber comparison. We separate these readings and distinguish
fixed-integer motion from fixed-position animation. This distinction is where
the dynamics of the support naturally reside.
\end{abstract}

\section{The support}

For \(n\geq 1\), define the positive-indexed support row \(S(n,k)\),
\(1\leq k\leq n^2\), by
\[
S(n,k)=
\begin{cases}
1, & \text{if } k=ab \text{ for some } 1\leq a,b\leq n,\\
0, & \text{otherwise.}
\end{cases}
\]
Thus the support is first a one-dimensional object,
\[
S(n,1),S(n,2),\ldots,S(n,n^2),
\]
recording which integers occur as entries of the \(n\times n\) multiplication
table.

\vspace{0.4em}
\noindent\textit{Note. This note uses the positive-indexed convention
\(1\leq a,b\leq n\) and \(1\leq k\leq n^2\).}
\vspace{0.6em}

\noindent
Equivalently, \(S(n,k)=1\) if and only if there exists a divisor \(d\mid k\)
with \(1\leq d\leq n\) and \(1\leq k/d\leq n\).

\noindent
The support forgets multiplicity but preserves occurrence. If
\[
M_n(k)=\#\{(a,b):1\leq a,b\leq n,\ ab=k\},
\]
then
\[
S(n,k)=1
\quad\Longleftrightarrow\quad
M_n(k)>0.
\]
Thus the support is the Boolean shadow of the multiplicity distribution.

\clearpage

\section{Euclidean coordinates}

Each integer \(k\) has a Euclidean decomposition relative to \(n\),
\[
k=qn+r,\qquad 0\leq r<n.
\]
We write \(E_n(k)=(q,r)\). This coordinate system is intrinsic to division by
\(n\). It is available at a fixed level \(n\), without comparing different
levels.

\noindent
For \(n\geq 1\), \(q\geq 0\), and \(0\leq r<n\), the multiplicity array is
\[
A(n,q,r)
=
\#\{(a,b):1\leq a,b\leq n,\ ab=qn+r\}.
\]
Whenever \(1\leq qn+r\leq n^2\), the support is the nonzero locus of this array:
\[
S(n,qn+r)=1
\quad\Longleftrightarrow\quad
A(n,q,r)>0.
\]
So the Euclidean coordinate system does not replace the support. It gives the
support a quotient--remainder reading.

\section{Finite chamber coordinates}

The row of length \(n^2\) can also be arranged as an \(n\times n\) bitmap.
Let
\[
F_n(k)=(u,v;n),
\qquad 0\leq u,v<n,
\]
denote the finite chamber coordinate of the cell occupied by \(k\), with the
lower-left chamber corner used as origin. The coordinate pair \((u,v)\) belongs
to the level-\(n\) chamber; the full finite-frame coordinate is therefore
\((u,v;n)\), not merely \((u,v)\).

\noindent
Let \(p=k-1\) be the zero-based linear index. Then
\[
u\equiv p \pmod n,
\qquad
v=n-1-\left\lfloor \frac{p}{n}\right\rfloor.
\]
Equivalently,
\[
u\equiv k-1 \pmod n,
\qquad
v=n-1-\left\lfloor \frac{k-1}{n}\right\rfloor.
\]
Conversely,
\[
k=(n-1-v)n+u+1.
\]
Thus the displayed chamber function is
\[
C_n(u,v)
=
S\bigl(n,(n-1-v)n+u+1\bigr),
\qquad
0\leq u,v<n.
\]
The animation of the support is the sequence of displayed chambers
\[
(C_n)_{n\geq 1}.
\]
Hence the finite chamber coordinate is not an external decoration. It is the
natural \(n\times n\) reading of the same one-dimensional support row.

\section{Relation between Euclidean and chamber coordinates}

The Euclidean and finite chamber coordinates are related by the two expressions
\[
k=qn+r,\quad 0\leq r<n,
\qquad
k=(n-1-v)n+u+1.
\]
Thus the conversion is determined by the positive-indexed reshaping of the row.

\noindent
From \(k=qn+r\), one obtains
\[
u\equiv r-1 \pmod n,
\qquad
v=
\begin{cases}
n-1-q, & r\neq 0,\\
n-q, & r=0.
\end{cases}
\]
Conversely, from \(k=(n-1-v)n+u+1\), one obtains
\[
r\equiv u+1 \pmod n,
\qquad
q=
\begin{cases}
n-1-v, & u\neq n-1,\\
n-v, & u=n-1.
\end{cases}
\]
The exceptional cases arise from positive indexing and from the fact that
multiples of \(n\) have remainder \(0\).

\section{Cartesian extension}

Once a finite chamber coordinate system has been chosen, the same coordinate
directions may be extended beyond the \(n\times n\) box, giving Cartesian
coordinates \((x,y)\in\mathbb Z^2\), or if desired \((x,y)\in\mathbb R^2\).
This extension forgets the finite frame number \(n\). Thus \((u,v;n)\) is a
coordinate inside a particular finite chamber, while \((x,y)\) is a coordinate
in an extended plane.
The distinction matters: \((x,y)\) may lie outside the level-\(n\) frame, while
\((u,v;n)\) is only defined inside that frame.

\section{Motion and Animation}

We reserve the word motion for fixed-integer Euclidean transport. Motion follows
the same integer \(k\) through changing Euclidean frames:
\[
k \longmapsto E_n(k) \longmapsto E_{n+1}(k).
\]

\noindent
For frame-to-frame chamber effects, we use the word animation. Animation
compares successive chambers under
\[
n\mapsto n+1.
\]

\noindent
The difference is essential. Motion has an invariant integer label. Animation
need not. It may compare the contents of corresponding chamber positions,
persistent regions, rays, bands, or other visible structures across consecutive
frames.

\noindent
In compact form:
\[
\text{motion follows }k;
\qquad
\text{animation compares chambers.}
\]
This distinction will be used throughout the rest of the note.

\section{The \(Z\)-frame and Zusean coordinates}

The \(Z\)-frame uses the Cartesian extension, but is not merely the Cartesian
extension. The extended plane supplies the ambient coordinates; the Zusean
reading is selected by animation, through comparison of successive chambers. It
is not defined by following one integer.

\noindent
Numerically, Zusean coordinates use the same ordered pairs as the ambient
Cartesian extension. What is additional is the frame-to-frame identification
of those pairs under animation.

\noindent
For the ambient Zusean plane we use the lower-left anchored extended chamber
plane,
\[
Z_{\mathrm{amb}}=\mathbb Z^2.
\]
A Zusean position is a point
\[
z=(\xi,\eta)\in Z_{\mathrm{amb}}.
\]
At level \(n\), the position \(z=(\xi,\eta)\) lies inside the chamber precisely
when
\[
0\leq \xi,\eta<n.
\]
In that case, its integer label is
\[
k_n(z)=(n-1-\eta)n+\xi+1.
\]
The \(Z\)-frame is selected through animation: the comparison of support
chambers under
\[
n\mapsto n+1.
\]

At a single fixed level \(n\), the Euclidean coordinate \(E_n(k)\) is immediately
defined. The \(Z\)-frame reading is not determined by one still image. It appears
through frame-to-frame animation: persistence, relative constancy, rays, boundary
effects, and stable visual displacement.
Thus \(E_n(k)=(q,r)\) is a static arithmetic coordinate, and Euclidean transport
gives the motion of a fixed integer. By contrast, the \(Z\)-frame is a
dynamically revealed coordinate frame for the animation of the chamber itself.
We call coordinates in this dynamically revealed frame Zusean coordinates.

\begin{center}
\textit{Konrad, die Zahlen haben dich nicht vergessen.}
\end{center}

Konrad Ernst Otto Zuse (1910--1995), engineer and computer pioneer.
Z3. Plankalk\"ul. \textit{Rechnender Raum} (\textit{Calculating Space}).

\medskip
\noindent
In compact form,
\[
\text{division defines }E;
\qquad
\text{display defines }F;
\qquad
\text{extension defines }(x,y);
\qquad
\text{animation selects }Z.
\]

\section{Multiplicity along fixed-integer motion}

The multiplicity of the fixed integer \(k\) at level \(n\) is
\[
M_n(k)
=
\#\{(a,b):1\leq a,b\leq n,\ ab=k\}
=
A(n,q_n,r_n),
\]
where \(k=q_n n+r_n\). Thus multiplicity along fixed-integer motion is the
trace of the master array along the moving Euclidean coordinate of \(k\):
\[
k\longmapsto(q_n,r_n)\longmapsto A(n,q_n,r_n).
\]

\noindent
Define the weighted remainder
\[
W_n(k)=M_n(k)r_n(k).
\]
Then
\[
\begin{aligned}
W_{n+1}(k)-W_n(k)
&=M_{n+1}(k)r_{n+1}(k)-M_n(k)r_n(k)\\
&=M_n(k)\bigl(r_{n+1}(k)-r_n(k)\bigr)
+\bigl(M_{n+1}(k)-M_n(k)\bigr)r_{n+1}(k).
\end{aligned}
\]
With
\[
\Delta r_n:=r_{n+1}(k)-r_n(k),
\qquad
\Delta M_n:=M_{n+1}(k)-M_n(k),
\]
this becomes
\[
\Delta W_n=M_n\,\Delta r_n+(\Delta M_n)\,r_{n+1}.
\]
Moreover,
\[
\Delta M_n
=
M_{n+1}(k)-M_n(k)
=
\#\{(a,b):ab=k,\ \max(a,b)=n+1\}.
\]
So the weighted motion separates into the transport of already admitted
multiplicity and the admission of new factor-pair witnesses at the boundary.
This does not alter the Euclidean transport law. It weights the transported
coordinate.

\begin{remark}
For the integer step \(n\mapsto n+1\), the admission term vanishes:
\[
(\Delta M_n)r_{n+1}=0.
\]
Indeed, if \(\Delta M_n>0\), a newly admitted factor pair has one factor
\(n+1\), so \(k\) is divisible by \(n+1\) and hence \(r_{n+1}(k)=0\).
Thus
\[
\Delta W_n=M_n\,\Delta r_n.
\]
The increased multiplicity weights subsequent transport once the remainder
is nonzero.
\end{remark}

\section{Fixed-position animation}

The preceding sections follow a fixed integer \(k\). When comparing different
levels, we use the convention that \(S(n,k)=0\) outside the range
\(1\leq k\leq n^2\).

The \(Z\)-frame requires a different comparison. Instead of fixing \(k\), fix a
Zusean position \(z=(\xi,\eta)\in Z_{\mathrm{amb}}\). At level \(n\), if
\(0\leq \xi,\eta<n\), this position corresponds to the integer
\[
k_n(z)=(n-1-\eta)n+\xi+1.
\]
At level \(n+1\), the same Zusean position corresponds to a different
integer,
\[
k_{n+1}(z)=(n-\eta)(n+1)+\xi+1,
\]
provided \(0\leq \xi,\eta<n+1\). For a position lying inside both
chambers, the represented integer changes by the exact amount
\[
k_{n+1}(z)-k_n(z)
=
(n-\eta)(n+1)-(n-1-\eta)n
=
2n-\eta.
\]
Thus fixed-position animation follows an explicitly changing integer label,
whose frame-to-frame increment depends on the vertical Zusean coordinate.
\ChangeStart{}Consequently,
\[
k_{n+2}(z)-2k_{n+1}(z)+k_n(z)=2,
\]
so fixed-position label motion has constant second difference \(2\).\ChangeEnd{}
Thus \(Z\)-frame comparison is not, in general, the motion of one fixed integer.
It is the animation of what occupies a fixed Zusean position under frame growth.

\ChangeStart{}For fixed nonnegative \(z=(\xi,\eta)\), once
\(n\ge\max\{\xi+2,\eta+1\}\),
\[
E_n(k_n(z))=(n-1-\eta,\xi+1),
\]
so under \(n\mapsto n+1\) the quotient rises by one while the Euclidean
remainder remains constant.\ChangeEnd{}

\noindent
Define
\[
U_n(z)=
\begin{cases}
S(n,k_n(z)), & 0\leq \xi,\eta<n,\\
0, & \text{otherwise.}
\end{cases}
\]
Then the Zusean support delta is
\[
\Delta_Z U_n(z)
=
U_{n+1}(z)-U_n(z).
\]
Equivalently, when \(z\) lies inside both chambers,
\[
\Delta_Z U_n(z)
=
S(n+1,k_{n+1}(z))-S(n,k_n(z)).
\]
This should be distinguished from the fixed-integer comparison
\[
\Delta_k S_n
=
S(n+1,k)-S(n,k).
\]

\medskip
\noindent
The distinction is visible already in the transition from \(n=3\) to \(n=4\).
The chambers are lower-left aligned: the gold outlines follow the fixed integer
\(k=4\), while the purple outlines keep the fixed Zusean position \(z=(2,0)\).

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{08_Figure_01_Chamber_Comparison.png}
\caption{Exact lower-left aligned chambers for \(n=3\) and \(n=4\), and their support difference.
Numbers in the first two panels are integer labels. Gold outlines follow the fixed integer \(4\); purple
outlines keep the position \((2,0)\). Blank space is outside the current finite frame.}
\end{figure}

\Needspace{9\baselineskip}
\noindent\textit{The two readings in this example are:}

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lcc}
 & Level \(3\) & Level \(4\) \\ \hline
Fixed \(k=4\): Euclidean address & \((1,1)\) & \((1,0)\) \\
Fixed \(k=4\): chamber address & \((0,1;3)\) & \((3,3;4)\) \\
Fixed \(k=4\): multiplicity & \(1\) & \(3\) \\
Fixed \(z=(2,0)\): label & \(9\) & \(15\) \\
Fixed \(z=(2,0)\): support & \(1\) & \(0\) \\
Fixed \(z=(0,1)\): label & \(4\) & \(9\) \\
Fixed \(z=(0,1)\): support & \(1\) & \(1\) \\
\end{tabular}
\end{center}

\noindent
For the fixed integer \(4\), the old witness is \((2,2)\), while level \(4\)
adds \((1,4)\) and \((4,1)\). At the fixed position \(z=(2,0)\), the label
changes from \(9\) to \(15\), so the support value changes from \(1\) to \(0\).
The integer \(9\) has not disappeared from the enlarged multiplication table; it
has moved to another chamber position. Thus persistent arithmetic support and a
vanishing bit at one fixed Zusean position are different statements.

\noindent
Because support is monotone under enlargement of the multiplication table,
\[
S(n,k)\leq S(n+1,k),
\]
and hence
\[
\Delta_k S_n\in\{0,1\}.
\]
By contrast, since each \(U_n(z)\) is binary while the represented integer may
change with the frame,
\[
\Delta_ZU_n(z)\in\{-1,0,1\}.
\]
The two expressions ask different questions.
The quantity \(\Delta_ZU_n(z)\) fixes a Zusean position and allows the
integer label to change; the quantity \(\Delta_k S_n\) fixes the integer
and allows its coordinates to change.

\noindent
This is the central distinction:
\[
\text{fixed-integer comparison belongs to motion;}
\]
\[
\text{fixed-position comparison belongs to animation.}
\]

\section{Zusean deltas}

The frame-to-frame effects visible in Zusean coordinates may be recorded as
Zusean deltas. These deltas are not, in general, Euclidean transport velocities
of a fixed integer. They belong to animation: the comparison of successive
support chambers under
\[
n\mapsto n+1.
\]

Informally, a Zusean delta records the apparent displacement, persistence, or
change of a chamber feature when the frame grows. Under a chosen feature
correspondence, a \(\Delta=0\) feature is fixed in Zusean coordinates. A
\(\Delta=1\)-type feature has one unit of displacement in the chosen Zusean
convention, and similarly for higher observed delta classes.

At the support level, if \(z\) denotes a Zusean position, then the support
change at that position is
\[
\Delta_Z U_n(z)
=
U_{n+1}(z)-U_n(z).
\]
This records whether the support value at the corresponding Zusean position
changes. It does not by itself record the displacement class of a visible
feature.

For this purpose, a feature at level \(n\) may be taken to be any chosen subset
\[
\mathcal F_n\subseteq Z_{\mathrm{amb}}.
\]
A Zusean feature correspondence is then a chosen map
\[
\Gamma_n:\mathcal F_n\to \mathcal F_{n+1}.
\]
This choice is additional data; it is not determined by the support alone.
If \(z\in \mathcal F_n\), its Zusean displacement under the chosen correspondence is
\[
\delta_Z z=\Gamma_n(z)-z.
\]
For a chosen Zusean correspondence, the observed delta classes are organized by
the values of \(\delta_Z z\), for example
\[
\delta_Z z=0,
\qquad
\delta_Z z=(1,0),
\qquad
\delta_Z z=(2,0),
\]
or by whatever displacement convention is fixed for the chosen Zusean
orientation.
Thus the deltas are native to the Zusean animation of the chamber. They are not
additional definitions of the support, and they are not replacements for
Euclidean transport. They are observed frame-to-frame phenomena made visible
once the support is read in Zusean coordinates.

\vspace{0.4em}
\noindent\textbf{Observation.} \textit{Some experimentally observed Zusean
delta classes appear to have predictive value under frame growth. This is an
empirical observation rather than a consequence of the support definitions
alone; a continuation rule requires a specified feature correspondence.}
\vspace{0.6em}

\section{The tension between the readings}

The support chamber is expressive because the same object admits several
coordinate readings at once.

\noindent
A fixed integer gives the trace
\[
k
\longmapsto
E_n(k)
\longmapsto
A(n,E_n(k))
=
M_n(k).
\]

\noindent
A fixed Zusean position gives a different trace,
\[
z
\longmapsto
k_n(z)
\longmapsto
E_n(k_n(z))
\longmapsto
A(n,E_n(k_n(z)))
=
M_n(k_n(z)),
\]
whenever \(z\) lies inside the corresponding chamber.
The first trace follows the same integer. The second trace follows the same
Zusean position, and therefore allows the integer label to change.
The frame-to-frame structure of the support lives in the tension between these
two traces.

\noindent
In particular, one may compare the fixed-integer multiplicity trace
\[
M_n(k)
\]
with the Zusean positional multiplicity trace
\[
M_n(k_n(z)).
\]
Likewise, for support alone, one compares
\[
S(n,k)
\]
with
\[
S(n,k_n(z)).
\]
Thus the support chamber is not merely a picture of the multiplication table.
It is the common site where fixed-integer motion and fixed-position animation
are read against the same support object.

\section{Continuation}

The same separation may be continued to real frame parameters \(y>0\). For
fixed \(k\geq 1\), write
\[
k=Q_y(k)y+R_y(k),
\]
where
\[
Q_y(k)=\left\lfloor\frac{k}{y}\right\rfloor,
\qquad
R_y(k)=k-yQ_y(k),
\qquad
0\leq R_y(k)<y.
\]

\noindent
Define the admitted multiplicity at real frame parameter \(y\) by
\[
M_y(k)
=
\#\bigl\{(a,b)\in\mathbb{Z}_{>0}^{\,2}:
ab=k,\ \max(a,b)\le y\bigr\}.
\]
Then \(R_y(k)\) is piecewise affine between quotient thresholds, with jumps
when \(Q_y(k)\) changes, while \(M_y(k)\) is a step function whose jumps occur
at factor-admission boundaries.

\noindent
Let
\[
W_y(k)=M_y(k)R_y(k).
\]
For any \(0<y_1<y_2\), one has the exact finite-increment identity
\[
W_{y_2}(k)-W_{y_1}(k)
=
M_{y_1}(k)\bigl(R_{y_2}(k)-R_{y_1}(k)\bigr)
+
\bigl(M_{y_2}(k)-M_{y_1}(k)\bigr)R_{y_2}(k).
\]
The first term records the change of the Euclidean remainder weighted by the
multiplicity already admitted at \(y_1\). The second term records the
contribution of factor pairs admitted between \(y_1\) and \(y_2\).

\noindent
On an interval containing neither a quotient threshold nor a
factor-admission boundary, both \(Q_y(k)\) and \(M_y(k)\) are constant. Hence
\[
\frac{d}{dy}R_y(k)=-Q_y(k)
\]
and
\[
\frac{d}{dy}W_y(k)
=
-M_y(k)Q_y(k).
\]

\noindent
Every factor-admission boundary is also a quotient threshold. Indeed, if a
factor pair \((a,b)\) is first admitted at
\[
t=\max(a,b),
\]
and
\[
m=\min(a,b),
\]
then
\[
k=tm,
\qquad
t=\frac{k}{m},
\qquad
R_t(k)=0.
\]
The converse need not hold: a quotient threshold need not be a
factor-admission boundary.

At quotient thresholds, \(R_y(k)\) is discontinuous. At factor-admission
boundaries, \(M_y(k)\) jumps. At simultaneous events, the finite-increment
identity above remains valid without requiring an additional differential
convention.
Thus the same separation persists in the real-parameter reading: Euclidean
motion belongs to the coordinate of the fixed number, while multiplicity
changes through boundary admission.

\section{Synthesis}

The starting point is the multiplication table. Each product admits a Euclidean
decomposition
\[
ab=qn+r,\qquad 0\leq r<n.
\]
The positive-indexed master array
\[
A(n,q,r)
=
\#\{(a,b):1\leq a,b\leq n,\;ab=qn+r\}
\]
records multiplicity. Its support
\[
S(n,q,r)=\mathbf 1_{\{A(n,q,r)>0\}}
\]
records visibility. Its parity shadow
\[
P(n,q,r)=A(n,q,r)\bmod 2
\]
records the residue of multiplicity modulo two.
The flattened self-indexing support row is obtained by writing \(k=qn+r\).

\Needspace{5\baselineskip}
Thus,
\[
S(n,k)
=
S\left(n,\left\lfloor\frac{k}{n}\right\rfloor,k\bmod n\right),
\qquad
1\leq k\leq n^2.
\]
Here self-indexing means that the position \(k\) records the visibility of the
integer \(k\) itself.
When this flattened row is arranged as an \(n\times n\) chamber, the same
support becomes the displayed support chamber studied here.

\noindent
Under frame growth, old products are re-expressed in the new Euclidean frame,
while new products enter through the enlarged boundary. Schematically,
\[
A_{n+1}
=
\Phi_n A_n
+
\text{boundary contribution}.
\]
Here \(\Phi_n A_n\) is transported old mass, while the second term records
the newly admitted boundary mass.
This gives the support chamber its basic grammar:
\[
\text{transport},\quad
\text{boundary admission},\quad
\text{support},\quad
\text{multiplicity},\quad
\text{parity},\quad
\text{projection}.
\]

The coordinate systems recorded locate this grammar more precisely. Euclidean
coordinates describe the motion of a fixed integer. Finite chamber coordinates
describe the displayed support row. Cartesian extension detaches the frame from
its finite box. Zusean coordinates are selected through the comparison of successive
chambers.
Equivalently,
\[
\text{division defines }E;
\qquad
\text{display defines }F;
\qquad
\text{extension defines }(x,y);
\qquad
\text{animation selects }Z.
\]
Thus the final distinction is
\[
\text{motion follows the same }k,
\]
whereas
\[
\text{animation compares successive chambers}.
\]\vspace{0.5em}

\noindent
The cloud chamber is where fixed-number motion, boundary admission, visible
support, hidden multiplicity, parity residue, projection, and Zusean animation
meet.

\vspace{0.7em}
\vspace{1em}

\noindent{\large\bfseries Following core Euclidean Decomposition papers}
\vspace{0.6em}

\begin{enumerate}
\item \textit{Euclidean Decomposition of the Multiplication Table}, 2026.

\item \textit{Divisor--Window Formula for the Euclidean Decomposition of the
Multiplication \mbox{Table}},~2026.

\item \textit{The Support of the Euclidean Decomposition of the Multiplication Table}, 2026.

\item \textit{Euclidean Transport Update for the Multiplication Table}, 2026.

\item \textit{Euclidean Transport of Multiplication}, 2026.

\item \textit{On the Motion of Numbers}, 2026.

\item \textit{Continuous Euclidean Transport}, 2026.
\end{enumerate}


\clearpage
\setcounter{page}{1}
\let\proposition\compproposition
\let\endproposition\endcompproposition
\let\remark\compremark
\let\endremark\endcompremark

\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{Source :} 15 septembre 2026. DOI de r\'ef\'erence : \href{https://doi.org/10.5281/zenodo.22776599}{10.5281/zenodo.22776599}.\\
  1 novembre 2026. \textit{Compl\'ement au canon.}
};
\end{tikzpicture}

\begin{proposition}[Same-integer chamber transport]
\ComplementStartMark{}Let \((\xi,\eta)\) be a level-\(n\) chamber position,
\(0\le\xi,\eta<n\), and let \(\Psi_n(\xi,\eta)\) be the position in the
level-\(n+1\) chamber representing the same integer
\[
k_n(\xi,\eta)=(n-1-\eta)n+\xi+1.
\]
Then
\[
\Psi_n(\xi,\eta)=
\begin{cases}
(\xi+\eta+1-n,\,\eta+1), & \xi+\eta\ge n-1,\\[1mm]
(\xi+\eta+2,\,\eta+2), & \xi+\eta<n-1.
\end{cases}
\]
The map is injective. In general it differs from the identity comparison of a
fixed chamber position.
\end{proposition}

\begin{proof}
The zero-based linear index of the represented integer is
\[
p=k_n(\xi,\eta)-1=(n-1-\eta)n+\xi.
\]
Rewrite it in base \(n+1\):
\[
p=(n-1-\eta)(n+1)+(\xi+\eta+1-n).
\]
If \(\xi+\eta+1-n\ge0\), this is already a valid remainder and gives the
first branch. If it is negative, borrow one block of size \(n+1\); the new
remainder is \(\xi+\eta+2\), giving the second branch. Every integer has a
unique chamber address at the new level, so the map is injective.
\end{proof}

\begin{proposition}[Exact real divisor window]
For a fixed positive integer \(k\) and real frame parameter \(y>0\),
\[
M_y(k)
=
\#\left\{d\mid k:\frac{k}{y}\le d\le y\right\}
=
\#\left\{d\mid k:\left\lceil\frac{k}{y}\right\rceil
\le d\le\lfloor y\rfloor\right\}.
\]
In particular, \(M_y(k)\) is a step function of \(y\).
\end{proposition}

\begin{proof}
Choosing the first factor \(d\mid k\) determines the ordered pair
\((d,k/d)\). It is admitted precisely when both factors are at most \(y\),
that is, when \(d\le y\) and \(k/d\le y\), equivalently
\(k/y\le d\le y\). Since \(d\) is integral, the second form follows.
\end{proof}

\begin{theorem}[Global signed support balance]
Let
\[
D_n=\#\{ab:1\le a,b\le n\}.
\]
With the zero extension of \(U_n(z)\) outside the finite chamber,
\[
\sum_{z\in\mathbb Z^2}\bigl(U_{n+1}(z)-U_n(z)\bigr)
=D_{n+1}-D_n\ge0.
\]
The sum is finite.
\end{theorem}

\begin{proof}
The chamber coordinate is a bijection between the \(n^2\) positive integer
addresses and the level-\(n\) chamber. Hence
\[
\sum_{z\in\mathbb Z^2}U_n(z)
=
\sum_{k=1}^{n^2}S(n,k)
=D_n.
\]
Subtract consecutive identities. The inequality follows because every old
factor pair remains admissible in the enlarged multiplication table, so the
set of represented product values is nested.
\end{proof}

\begin{theorem}[Global weighted real-frame transport]
Fix \(k\ge1\), put
\[
Q_y=\left\lfloor\frac{k}{y}\right\rfloor,
\qquad
R_y=k-yQ_y,
\qquad
W_y=M_y(k)R_y,
\]
and let \(0<a<b\). Then
\[
W_b-W_a
=
-\int_a^b M_y(k)Q_y\,dy
+
\sum_{\substack{m\ge1\\ a\le k/m<b}}
\frac{k}{m}\,M_{k/m}(k).
\]
Only finitely many terms occur in the sum.
\end{theorem}

\begin{proof}
The quotient thresholds \(k/m\) are locally finite on \((0,\infty)\). Between
successive thresholds, both \(Q_y\) and \(M_y(k)\) are constant, hence
\[
\frac{dW_y}{dy}=-M_y(k)Q_y.
\]
At a threshold \(t=k/m\), the remainder has left-continuous value \(0\) and
right limit \(t\). The admitted multiplicity immediately to the right is the
value \(M_t(k)\), so the rightward jump of the weighted remainder is
\[
tM_t(k)=\frac{k}{m}M_{k/m}(k).
\]
Summing the affine changes and threshold jumps over \([a,b]\) gives the
formula. The half-open condition \(a\le t<b\) follows from the left-continuous
representative at the endpoints.
\end{proof}

\begin{corollary}[Weighted Stieltjes transport law]
On the open parameter axis \((0,\infty)\), in the sense of signed Radon
measures, equivalently distributions,
\[
dW_y(k)
=
-M_y(k)Q_y(k)\,dy
+
\sum_{m\ge1}
\frac{k}{m}M_{k/m}(k)\,\delta_{k/m}.
\]
The atomic sum is locally finite. No additional admission atom is required.
\end{corollary}

\begin{proof}
On each threshold-free interval the derivative is the absolutely continuous
term above. At \(y=k/m\), the atom is exactly the right-minus-left jump of
\(W_y(k)\), already computed as \((k/m)M_{k/m}(k)\). Any factor admission
occurring at that same threshold is already included in the post-admission
multiplicity \(M_{k/m}(k)\), while the exact remainder at the event is zero;
there is therefore no separate unaccounted-for admission atom.
\end{proof}

\begin{remark}
The local differential identity is recovered on every interval avoiding
thresholds, where the atomic term vanishes. The global formula is an extension
of that local law, not a repair of it.\ComplementEndMark{}
\end{remark}

\clearpage
\section*{Bibliographical note}
\noindent\emph{20 December 2026.}

The canonical text and its \emph{Complément au canon} retain their original
texts, dates, illustration and statement numbering. This note supplies
connections to the literature and consequences of the recorded formulas.

\subsection*{The two comparisons}
The present paper closes the original eight-paper core of the Euclidean
Decomposition of the Table of Multiplication. The array and divisor-window
descriptions [B1, B2] and their support [B3] provide the underlying arithmetic
object. The discrete transport update [B4, B5], number-first motion [B6] and
continuous base transport [B7] provide the fixed-integer reading. Here the
distinction is between re-expressing one integer and comparing the occupancies
of one position in consecutive frames.

In the lower-left convention, let \(\Psi_n\) be the same-integer injection
of Proposition~1 of the complement. For a finitely supported function
\(f\) on the level-\(n\) chamber, let \((\Psi_n)_*f\) take the value
\(f(z)\) at \(\Psi_n(z)\), and zero off the image.
Writing \(P_n=\{ab:1\le a,b\le n\}\), the distinction yields the exact
support identity
\[
U_{n+1}=(\Psi_n)_*U_n+I_n,
\qquad
I_n(z)=\mathbf 1_{\{k_{n+1}(z)\in P_{n+1}\setminus P_n\}}
\]
inside the enlarged chamber, with \(I_n=0\) elsewhere. The two terms have
disjoint supports: the first preserves the old integer labels, and the second
contains precisely the newly represented integers. Thus integer-following
transport has no support loss. In contrast the fixed-position delta
\(\Delta_ZU_n=U_{n+1}-U_n\) may be negative at individual positions.
Its sum equals the number of new products,
\[
\sum_z\Delta_Z U_n(z)=D_{n+1}-D_n
=\text{A062854}(n+1),\qquad D_n=\text{A027424}(n).
\]
These sequences [B10] are the table cardinality and its first differences.
If \(G_n\) and \(L_n\) count, respectively, positions gaining and losing
support, then \(G_n-L_n=D_{n+1}-D_n\) and
\(G_n+L_n=\sum_z|\Delta_ZU_n(z)|\).
For the displayed \(3\to4\) example, \(G_3=7\) and \(L_3=4\).
The net gain is three; the eleven positional changes are not eleven new integers.

\medskip
The naming of the Zusean reading is an explicit homage to Konrad Zuse.
His \emph{Rechnender Raum} [B8] supplies the historical reference for the
name, not a claim that the chamber construction is his model of physical
space. The lower-left frame identification is the one used here; the
support difference does not prescribe a feature correspondence or a
cellular-automaton evolution law.

\clearpage
\subsection*{Admission and finite weighted variation}
The measure identity in the complement is a concrete bounded-variation
decomposition [B9], extending the unweighted real transport of [B7].
Unlike the unweighted remainder, the admitted weighted remainder
\(W_y(k)=M_y(k)R_y(k)\) vanishes identically before the first admission
\[
e(k)=\min_{d\mid k}\max(d,k/d)=\text{A033677}(k).
\]
For \(y>k\) its value is the constant \(k\tau(k)\), where
\(\tau(k)=\text{A000005}(k)\) counts positive divisors [B11].
The only nonzero jump contributions are therefore within a finite interval
of positive bases. Let \(H_j=\sum_{m=1}^{j}1/m\) denote the harmonic
numbers [B12] and write
\[
J(k)=\sum_{m\ge1}\frac{k}{m}M_{k/m}(k)
\]
for the mass of all positive jumps. The divisor-window interpretation
allows the sum to be evaluated by exchanging the order of the two finite
nonzero sums. Indeed,
\[
\max(d,k/d)\le\frac{k}{m}
\quad\Longleftrightarrow\quad
m\le\min(d,k/d)
\qquad(d\mid k).
\]
Consequently,
\[
J(k)=k\sum_{d\mid k}H_{\min(d,k/d)}.
\]
The absolutely continuous part of the weighted transport law is
nonpositive and all its atoms are nonnegative. Integrating the law
between any \(0<a<e(k)\) and \(b>k\) yields
\[
\int_0^\infty M_y(k)Q_y(k)\,dy=J(k)-k\tau(k).
\]
Adding the absolute mass of the two parts gives the global variation
\[
\operatorname{Var}_{(0,\infty)}(W_\bullet(k))
=k\left(2\sum_{d\mid k}H_{\min(d,k/d)}-\tau(k)\right).
\]
This is finite for every positive integer \(k\). In particular it is
\(2k\) for prime \(k\), since both ordered factorizations have smaller
factor one. (For \(k=1\) the variation equals one.)

The conclusion contrasts with the infinite variation near zero of
\(R_y(k)\) in [B7]: admission removes the accumulation of nonzero
weighted jumps at zero. The atom at an admission threshold already uses
the post-admission multiplicity, so the formula does not add a second
admission atom. These identities are direct consequences of the complement,
recorded here with their derivations rather than asserted as new results
in the theory of bounded variation.

\end{document}